\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[title]{appendix}
\usepackage{alltt}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A quasilinear bound for positive roots of p-adic circuit systems}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\ac}{\operatorname{ac}}
\title{A quasilinear bound for positive roots of \(p\)-adic circuit systems}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 1, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24721534}\\
\small \href{https://github.com/6/clank-lab/tree/padic-circuit-roots-v3/results/padic-circuit-roots/lean}{Lean development}}

\begin{document}
\maketitle
\begin{abstract}
Rojas's Local Fewnomial Conjecture (2007) predicts, for each fixed excess $k$ of monomials over variables, bounds polynomial in the dimension $n$ on the nonsingular roots with all coordinates of phase one, uniformly over the real, complex and odd-prime $p$-adic fields. Over $\mathbb{Q}_p$ phase one means leading $p$-adic digit $1$, and we call such roots positive. For $n$ polynomials in $n$ variables with $n+2$ monomials in total and every odd prime $p$, we prove that the number of positive nonsingular roots in $\mathbb{Q}_p^n$ is $O(n\log^*n)$ uniformly in $p$, and at most $512(n+1)$ for $p\ge n+1$; with the real and complex cases it gives the conjectured bounds for $k=2$. The proof reduces the system to one equation on a line, limits the residue disks that can contain roots by $p$-adic divisibility, and bounds the roots in each disk. Phillipson and Rojas constructed $n+1$ roots, and a linear bound uniform in $p$ remains open. The general bound stated earlier is $(Cn)^n$, and the bound $2n+2$ of Goldstein, Rojas, Stone and Vera for odd $p\ge n+1$ needs hypotheses on the coefficients. Over $\mathbb{Q}_2$ an exponential factor is needed and suffices. Lean checks the explicit bound behind these estimates, stated through a recurrence; the $O(n\log^*n)$ form is derived outside Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
How many roots can a polynomial system have when it has few monomials,
whatever its degrees? Over the \(p\)-adic numbers, Rojas proved finiteness from results of
Denef and van den Dries and of Lipshitz \cite[\S1.2]{PR}, \cite[\S1]{GRSV}. Rojas's arithmetic Descartes
rule \cite[Theorem 1]{Rojas} states an explicit bound, which Phillipson
and Rojas tabulate \cite[\S1.2]{PR}: for \(n\) equations in \(n\)
variables with \(n+2\) monomials in total it has the form \((Cn)^n\), while
their systems have \(n+1\) roots \cite[Theorems 1.5 and 1.6]{PR}.
Goldstein, Rojas, Stone and Vera describe explicit bounds for \(n\ge2\) as
known only under tropical genericity \cite[\S1]{GRSV}; Appendix~\ref{corrections}
notes a gap in the general argument. For
the roots in Rojas's Local Fewnomial Conjecture we prove a bound of order
\(n\log^*n\) for every odd prime \(p\).

Let \(L\) be \(\mathbb R\), \(\mathbb C\) or \(\Qp\). Following Phillipson
and Rojas \cite[Definition 1.1]{PR}, a nonzero \(x\in L\) has \emph{phase
one} if \(x/|x|=1\) for \(L=\mathbb R,\mathbb C\), and if \(\ac(x)=1\) for
\(L=\Qp\). Here \(\ac(x)=p^{-v(x)}x\bmod p\), with \(v(p)=1\), is the
angular component, or leading \(p\)-adic digit, of \(x\). Goldstein, Rojas,
Stone and Vera \cite[\S1.1]{GRSV} denote the subgroup
\(p^{\mathbb Z}(1+p\Zp)\) of such \(p\)-adic numbers \(\mathbb Q_{p,+}\),
by analogy with \(\mathbb R_+\); we call its elements, and real numbers
\(x>0\), \emph{positive}. A torus root lies in \((L^*)^n\) and is positive
if each coordinate is. A \emph{circuit system} is a square system in \(n\)
variables with exactly \(n+2\) exponent vectors in the union of its
supports. Proper subsets may be affinely dependent, and individual
equations may omit monomials. Let \(Y_L(n,k)\) be the supremum, over all
systems of \(n\) Laurent polynomials over \(L\) in \(n\) variables with
\(n+k\) distinct monomials in total, of the number of positive
nonsingular torus roots \cite[Definition 1.1]{PR}.

Rojas's 2007 Local Fewnomial Conjecture \cite[\S1.2]{PR} asks for
absolute constants \(C_2\ge C_1>0\) such that for every
\(L\in\{\mathbb R,\mathbb C,\mathbb Q_3,\mathbb Q_5,\ldots\}\) and
all \(n,k\ge2\),
\[
 (n+k-1)^{C_1\min(n,k-1)}\le Y_L(n,k)
 \le (n+k-1)^{C_2\min(n,k-1)} .
\]
At \(k=2\) both sides are powers of \(n+1\).

\begin{theorem}\label{thm}
Let \(p\) be an odd prime and \(n\ge1\). Let \(F\) consist of \(n\) Laurent
polynomials over \(\Qp\) in \(n\) variables. Suppose their combined support
contains exactly \(n+2\) distinct exponent vectors. The set of positive
torus roots of \(F\) at which the Jacobian determinant is nonzero is finite
and has cardinality at most
\[
       256(n+1)\bigl(1+r_p(\Lambda)\bigr),\qquad \Lambda=\lfloor\log_p(2n+2)\rfloor,
\]
where \(r_p(\Lambda)\) is the number of terms \(\tau_i\le\Lambda\) of the
sequence \(\tau_1=1\), \(\tau_{i+1}=\tau_i+p^{\tau_i}\). In particular the
cardinality is at most \(512(n+1)\) whenever \(p\ge n+1\), and at most
\(768(n+1)\) whenever \(2n+2<3^{85}\).
\end{theorem}
The \(\tau_i\) are distinct positive integers, so \(r_p(\Lambda)\le\Lambda\).
Since \(\tau_{i+1}\ge2^{\tau_i}\), \(\tau_i\) is at least a tower of
\(i-1\) twos, so \(r_p(\Lambda)\le1+\log^*_2\Lambda\) for \(\Lambda\ge1\). For \(p=3\)
the sequence is \(1,4,85,85+3^{85},\ldots\), and
\(3^{85}\approx3.6\cdot10^{40}\). The bound is therefore \(O(n\log^*n)\)
uniformly in odd \(p\), polynomial where the general bound stated earlier
was exponential. Whether \(O(n)\) holds uniformly in odd \(p\) remains open.

Over \(\mathbb R\) and \(\mathbb C\) the case \(k=2\) is known:
\(Y_{\mathbb R}(n,2)=Y_{\mathbb C}(n,2)=n+1\). Bihan's Theorem~A bounds
the positive solutions of a generic real system supported on a circuit by
\(n+1\) and shows that this is attained \cite{Bihan}. Since a nonsingular root forces affine span
(Section~\ref{gale}) and a small generic perturbation keeps nonsingular
positive roots, it gives \(Y_{\mathbb R}(n,2)\le n+1\). Phillipson and
Rojas attribute this upper bound to Bertrand, Bihan and Sottile
\cite[\S1.2]{PR}, whose theorem bounds all real solutions, not only the
positive ones, of a generic real system on a primitive circuit by \(2n+1\)
\cite[Theorem~5.7]{BBS}. Genericity is needed: \(f_1=f_2=(1+x_1)(1+x_2)\)
has a line of real solutions. The complex and real suprema agree
\cite[Theorem 1.10]{PR}.

\begin{corollary}\label{cor}
For \(n\ge2\) and \(L\in\{\mathbb R,\mathbb C,\mathbb Q_3,\mathbb Q_5,\ldots\}\),
\[
                         n+1\le Y_L(n,2)\le(n+1)^7 .
\]
\end{corollary}
\begin{proof}
The cited results give the lower bound and the Archimedean cases.
For odd \(p\), Theorem~\ref{thm} and \(r_p(\Lambda)\le\Lambda\) give at most
\(256(n+1)(1+\lfloor\log_3(2n+2)\rfloor)\) roots. At \(n=2\) this is
\(1536\le3^7\). For \(n\ge3\), \(2(n+1)<3^{n+1}\), hence the logarithmic
factor is at most \(n+1\). Since \(256\le(n+1)^5\), the bound is at most
\((n+1)^7\).
\end{proof}
Thus \(C_1=1\) and \(C_2=7\) suffice at \(k=2\) for every field in the
conjecture. Phillipson and Rojas observe that over the \(p\)-adic fields
the upper bound holds for \(n\le k-1\) “at least for \(C_2\ge7\)”
\cite[\S1.2]{PR}, so at \(k=2\) the open range was \(n\ge2\). For
trinomials the maximum is three when \(p\ge5\) \cite[Theorem 1.2(5)]{PR},
\cite[\S1.1]{RZ}, from the bound of Avendaño and Krick \cite[Theorem
1.4]{AK}; the proof of their Theorem~1.6 constructs three simple positive
roots. At \(p=3\) the maximum is four. Zhu proved that an integer
trinomial has at most four roots in \(\mathbb Q_3\) with leading digit one
\cite{Zhu} (see \cite[\S1.1]{RZ}). Appendix~\ref{corrections}(7) reduces every
trinomial over \(\mathbb Q_3\) to this case. The trinomial \(x^{10}-10x+738\) has four
\cite[Examples 1.4 and 1.6]{KRRZ}, \cite[Examples 2.10 and 6.3]{RZ}.

The conjecture excludes \(\mathbb Q_2\), where every nonzero element is
positive, sign changes of coordinates can give roots with the same image
on the line of Section~\ref{gale}, and some systems have exponentially
many roots (Section~\ref{q2sec}).

Goldstein, Rojas, Stone and Vera prove \(2n+2\) for odd \(p\ge n+1\)
\cite[Theorem 1.5]{GRSV}; for \(p=2\) see Appendix~\ref{corrections}(6). Their hypotheses
concern their one-variable reduction, with \(n\) affine factors and a
factor \(u\): (a) both coefficients of each affine factor are nonzero,
and (b) the zeros of the factors with positive exponent are distinct modulo
\(p\) from those with negative exponent, where the zero \(0\) of \(u\)
counts on the side of its exponent when the exponent is nonzero.
They write: “In future work, we hope to remove Hypotheses (a) and (b) and
at last give an explicit upper bound for \(N_p^{n+2,n}\), at least for
\(p\ge n+1\)” \cite[p.~3]{GRSV}, where \(N_p^{n+2,n}=Y_{\Qp}(n,2)\).
Theorem~\ref{thm} gives such a bound for every odd prime, of the same
linear order for \(p\ge n+1\); their constant is sharper on their class.

Their proof builds on the root counting of Rojas and Zhu \cite{RZ}. For
odd \(p>n\), Goldstein's dissertation gives \(2n+2\) under conditions on
the support, the maximal coefficient minors and the reduced Gale ratios
\cite[Theorem 2.3.10]{Goldstein}. The poster announces a full version
\cite[p.~3]{GRSV}, which may overlap with this work, as may the
explicit bounds announced in Rojas's August 2025 talk \cite{RojasTalk}.

Koiran, Portier and Rojas bound the number of valuation vectors, not of
roots per vector, for circuit systems with support in general position
\cite[Theorem 1.10(2)]{KPR} and for sums of two products whose lower hulls share
no vertex \cite[Corollary 1.5]{KPR}. Avendaño and Ibrahim count roots under
finiteness of the tropical prevariety, binomial initial forms and semiregularity \cite[Definition
4.1 and Theorem 1.1]{AI}. Circuit systems need not satisfy them.

Lean~4 with mathlib checks Theorem~\ref{thm}, with its recurrence, and
the \(p\)-adic upper bound in Corollary~\ref{cor} (Section~\ref{formal}).
Appendix~\ref{corrections} lists corrections to version~2.

\section{Proof overview}
\begin{enumerate}
\item At a nonsingular root the \(n+2\) exponent vectors have one
independent affine relation. Gale duality, as used over \(\Qp\) by
Goldstein, Rojas, Stone and Vera \cite[\S1.2]{GRSV} after Bihan and
Sottile \cite{BS}, reduces the system to one equation \(R(u)=1\) on a
line, with \(R\) a product of powers of linear factors, and each
parameter \(u\) comes from at most one positive root.
\item Group the parameters by their distances to the zeros and poles of
\(R\), which form a tree of disks. Along an edge of the tree, \(R\) is a
constant times \(w^s\) times factors near \(1\), where \(w\) is centered
on the edge and \(s\) sums the exponents of the nearer zeros and poles.
If \(s\ne0\), valuation alone allows one depth. If \(s=0\), the \(p\)-adic
logarithm turns \(R=1\) into \(G=0\) for a Laurent series with
\(wG'=wD\), where \(D=R'/R\) has at most \(n\) zeros.
\item A root then needs a cancellation among the leading terms of \(G\).
Divisibility of \(k\) by powers of \(p\) restricts which terms \(w^k\)
can lead, and leaves only \(O(r_p(\Lambda))\) depths between marked
points (Lemma~\ref{depth}). Each location holds at most one residue
disk of eligible parameters.
\item Each residue disk contains at most \(16+2J\) parameters, where \(J\)
counts zeros of \(D\) over an algebraic closure in a slightly larger
disk, and the larger disks are disjoint (Lemma~\ref{disk}).
\end{enumerate}

\section{The equation on a line}\label{gale}
\begin{proof}[Proof of Theorem~\ref{thm}, reduction to one variable]
Choose one monomial in the combined support, divide every equation by it, and let
\(y_1,\ldots,y_{n+1}\) be the remaining monomials, with exponent matrix
\(E\) having \(n+1\) rows. In the new variables the system is
\(c+Ay=0\), where \(c\in\Qp^n\) is the column of constant coefficients
and \(A\) is the \(n\)-by-\((n+1)\) matrix of the other coefficients.
At a torus zero this normalization rescales the Jacobian by a nonzero
scalar. The differential of the monomial map is
\(\operatorname{diag}(y)E\operatorname{diag}(x)^{-1}\).
Thus a nonsingular zero forces both \(E\) and \(A\) to have rank \(n\).
If such a zero exists, the affine solution set is a line
\(y=c'+du\). Call a parameter \(u\in\Qp\) \emph{eligible} if it is
the image on this line of a positive nonsingular torus root.

Choose a nonzero integral relation \(\beta\) among the rows of \(E\).
The character \(y^\beta\) is one on the monomial image. Its differential
at an image point has rank one and annihilates the image of the
monomial differential, hence has that image as its kernel. If the
restriction \(R(u)=(c'+du)^\beta\) were identically one, the line
direction \(d\) would therefore be the image of a nonzero tangent vector
killed by the original Jacobian. Any other constant gives no roots.
Moreover, two positive roots with the same \(u\) have componentwise
quotient in the kernel of the monomial map. By the adjugate of a nonzero
maximal minor of \(E\), each quotient coordinate is a root of unity. The
positive subgroup is torsion-free for odd \(p\), by valuation and the
injective logarithm on \(1+p\Zp\). It suffices to bound the distinct
eligible parameters.

After combining factors with the same zero and omitting zero total
exponents, write
\[
    R(u)=c_0\prod_{i=1}^{m}(u-a_i)^{e_i},\qquad
    D(u)=\frac{R'(u)}{R(u)}=\sum_{i=1}^{m}\frac{e_i}{u-a_i}.
\]
The \(a_i\in\Qp\) are distinct, \(1\le m\le n+1\), and each
\(e_i\in\mathbb Z\setminus\{0\}\). Each center \(a_i\) is the zero of
some affine coordinate \(y_j=d_j(u-a_i)\). At an eligible parameter,
\(y_j\) is a monomial in positive coordinates and is itself positive.
Thus \(\ac(u-a_i)=\ac(d_j)^{-1}\) is fixed for every \(i\).
The numerator of \(D\) over the product of its \(m\) distinct poles
has degree at most \(m-1\) and is nonzero.
\end{proof}

\section{How many disks can contain roots?}
For \(u\in\Qp\) away from the centers, its \emph{depth} is
\(t=\max_i v(u-a_i)\in\mathbb Z\). Choose a center \(a\) attaining it.
The disk \(v(z-a)\ge t\) is independent of the choice; together with
\(t\) it is the \emph{location} of \(u\). Every center in this disk has
distance of valuation exactly \(t\) from \(u\). Fixing any one of those
centers, its prescribed leading digit places all eligible \(u\) with this
location in one residue disk \(B(u)=u+p^{t+1}\Zp\). Every point of
\(B(u)\) has the same valuations against all centers, so residue disks
from distinct locations are disjoint.

For a center \(a_i\), the disks \(v(z-a_i)\ge t\) with \(t\in\mathbb R\)
form its \emph{path}. The paths of \(a_i\) and \(a_j\) coincide for
\(t\le v(a_i-a_j)\) and separate after it (for \(0\) and \(p^2\), at depth
\(2\)), so together they form a tree.
A \emph{branch point} is a location, a disk with its depth, where paths
separate. An \emph{edge} is
a maximal open depth interval on one path that contains no branch point,
including the ray beyond the last one. A finite zero \(\gamma\) of \(D\)
over an algebraic closure projects to the disk about a closest center at
depth \(\max_i v(\gamma-a_i)\). Cutting the edges at these projections
gives \emph{segments}.

\begin{lemma}\label{depth}
Let \(\Lambda=\lfloor\log_p(2m)\rfloor\), where \(m\) is the number of
centers of \(R\), and \(r=r_p(\Lambda)\) as in Theorem~\ref{thm}. The number
\(N\) of distinct residue disks \(B(u)\) for eligible parameters \(u\)
satisfies \(N<(6r+14)m\).
\end{lemma}
\begin{proof}
The tree has at most \(m-1\) branch points because each split adds at
least one path. Write \(\kappa\) for their number. Truncating the rays gives a finite
tree with \(\kappa\) branch vertices and \(m+1\) endpoints, one of them
on the outer ray. It has \(\kappa+m\le2m-1\) edges. For \(m=1\) the
entire line of depths is one edge.
Mark also the locations of the projections of the at most \(m-1\) finite zeros of \(D\).
This leaves at most \(3m-2\) open segments and \(2m-2\) marked points.

On an edge, ignoring the projections for now, choose a center \(a\) on its path
and put \(w=u-a\), \(b_i=a_i-a\). A center is inner if \(v(b_i)>t\)
and outer if \(v(b_i)<t\), with \(v(0)=+\infty\).
For a Laurent polynomial \(\sum c_k w^k\), its Gauss valuation at
depth \(t\) is \(v_t=\min_k(v(c_k)+kt)\) (see
\cite[Chapter~6, \S\S1.4 and 1.7]{Robert} for the growth modulus of
power and Laurent series). This valuation adds on
products since, at the sum of the last minimizing indices, only the product
of those two coefficients attains the minimum. It therefore extends
to rational functions by subtraction. For a convergent Laurent
expansion the same coefficient formula follows by taking finite
truncations. On any closed subinterval inside the annulus the tails
tend uniformly to zero. Clearing denominators gives the rational
function's valuation when it has such an expansion.

On each open segment between marks or beyond the last mark, \(\Phi(t)=v_t(wD(a+w))\) is affine.
Indeed a factor \(u-\gamma\) contributes \(\min(t,v(\gamma-a))\).
An interior break from a zero \(\gamma\) occurs at its maximum
contact with the centers, hence at a marked projection.

Let \(s\) be the sum of the inner exponents. For a constant \(C\) along
the edge,
\[
 R=Cw^s\prod_{\text{inner},\,b_i\ne0}(1-b_i/w)^{e_i}
          \prod_{\text{outer}}(1-w/b_i)^{e_i}.
\]
\emph{If \(s\ne0\)}, a root requires \(v(C)+st=0\), giving at most
one depth. \emph{If \(s=0\)}, all the parenthesized factors at an
eligible \(u\in\Qp\) lie in \(1+p\Zp\), so \(C\) does too. Applying
the additive logarithm to the product \(R(u)=1\) gives the necessary
equation
\[
              G(w)=\log C+\sum_{k\ne0}g_k w^k=0,
              \qquad wG'(w)=wD(a+w).
\]
The Laurent series converge on this open annulus.

Let \(h(t)\) be the minimum of \(v(g_k)+kt\) over the nonzero
nonconstant coefficients. At integral depth substitute \(w=p^t z\).
For \(k>0\) the two coefficients in the new coordinate are
\[
 g_kp^{kt}=-\frac1k\sum_{\rm outer}e_i(p^t/b_i)^k,\qquad
 g_{-k}p^{-kt}=-\frac1k\sum_{\rm inner}e_i(b_i/p^t)^k .
\]
Each is \(-T_k/k\) for a power sum
\(T_k=\sum_{\nu=1}^q e_\nu\lambda_\nu^k\) with \(q\le m\) and
\(\lambda_\nu\in p\Zp\).
The polynomial \(\prod_\nu(X-\lambda_\nu)\) gives a recurrence for
the power sums \(T_k\). The coefficient of \(T_{k-i}\) has valuation
at least \(i\). If the first \(q\) sums vanish, the whole side
vanishes. Otherwise their minimum valuation \(\mu\) gives, by induction,
\[
                  v(T_k)\ge\mu+\max(0,k-q).
\]
For \(k>2q\), \(k-q>\log_2 k\ge v_p(k)\). Such an index has
\(v(T_k/k)>\mu\), whereas some index at most \(q\) gives valuation at
most \(\mu\). Hence every index attaining \(h(t)\) has
\(0<|k|\le2m\), so \(v_p(k)\le\Lambda\). Here \(G\) is nonconstant,
because \(wG'=wD(a+w)\ne0\), so \(h\) is finite.

On a compact subinterval, only finitely many terms can meet the
valuation of any one nonzero term, by the uniform tail estimate above.
Thus \(h\) is locally the minimum of finitely many affine functions of
distinct nonzero slopes. A zero of \(G\) requires either
\(h(t)=v(\log C)\) if \(\log C\ne0\), or a tie between nonconstant
minimizers. The first alternative occurs at most twice, since \(h\) is
concave, as a minimum of affine functions, with no horizontal piece. If \(k\) attains
\(h\) at \(t\) and \(k'\) at \(t'>t\), adding the two minimality
inequalities gives \((k'-k)(t'-t)\le0\), so minimizers decrease weakly
with depth.

Fix one of the open segments. There
\(\Phi(t)=\min_k(v(g_k)+v_p(k)+kt)\) is affine, so it equals one of these
lines and has an integer slope \(\sigma\). Every line lies on or above
\(\Phi\) on the segment, hence on its closure. Call an integral depth
\(t\) \emph{interior} if \(t-1\) and \(t+1\) lie in the closure. At most
two integral depths of the segment are not interior.

\emph{Window.} If \(k\) attains \(h\) at an interior depth \(t\), then
\(|k-\sigma|\le v_p(k)\). Indeed \(v(g_k)+kt=h(t)\le\Phi(t)\), since each
line of \(\Phi\) exceeds the corresponding line of \(h\) by
\(v_p(k)\ge0\). At \(t-1\), \(v(g_k)+v_p(k)+k(t-1)\ge\Phi(t)-\sigma\), and
subtracting gives \(k-\sigma\le v_p(k)\). The depth \(t+1\) gives
\(\sigma-k\le v_p(k)\).

\emph{Tower separation.} Let \(\mathcal W\) be the set of indices \(k\ne0,\sigma\)
with \(|k|\le2m\) and \(|k-\sigma|\le v_p(k)\). If \(k=\sigma+\epsilon d\)
and \(k'=\sigma+\epsilon d'\) with \(\epsilon=\pm1\) and \(0<d<d'\), then
\(p^d\mid k\) and \(p^{d'}\mid k'\), so \(p^d\mid d'-d\) and
\(d'\ge d+p^d\). Moreover \(d\le v_p(k)\le\Lambda\). By induction the
\(i\)th smallest gap on one side is at least \(\tau_i\), so
\(|\mathcal W|\le2r\).

At an interior depth with a tie, every minimizer lies in \(\{\sigma\}\cup \mathcal W\).
Map each such depth to its largest minimizer. For two such depths
\(t<t'\), the largest minimizer at \(t'\) is at most the smallest at
\(t\), which is smaller than the largest at \(t\). The map is therefore
injective and misses the least element of \(\{\sigma\}\cup \mathcal W\), so there are
at most \(2r\) interior tie depths. With the two non-interior depths
and the two depths where \(h(t)=v(\log C)\), each segment carries at most
\(2r+4\) root depths. Adding the marked points gives
\(
 N\le(3m-2)(2r+4)+(2m-2)<(6r+14)m .
\)
\end{proof}

\section{How many roots lie in one disk?}
\begin{lemma}\label{disk}
Let \(B(u)\) be a residue disk of radius \(\varrho\) containing an eligible
parameter. If \(J\) counts the zeros of \(D\) over an algebraic closure,
with multiplicity, in
the concentric closed disk of radius \(\varrho\sqrt p\), then \(B(u)\)
contains at most \(16+2J\) eligible parameters.
\end{lemma}
Its proof, a Rolle-type count on a valuation polygon, is in Appendix~\ref{diskproof}.
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm}]
The residue disks have centers in \(\Qp\) and radii in \(p^{\mathbb Z}\).
The distance between the centers of disjoint disks exceeds the larger
radius and hence is at least \(p\) times that radius. Their enlargements by
\(\sqrt p\) are disjoint even over the algebraic closure, so
\(\sum J\le m-1\). Lemmas~\ref{depth} and~\ref{disk} give at most
\(16N+2(m-1)<(96r+226)m\le256m(1+r)\) eligible parameters. Substitute
\(m\le n+1\); \(r_p\) is nondecreasing. For \(p\ge n+1\) we have
\(2(n+1)<p^2\), so \(\Lambda\le1<\tau_2\) and \(r\le1\). If
\(2n+2<3^{85}\) then \(\Lambda\le84<\tau_3=1+p+p^{1+p}\), so \(r\le2\).
\end{proof}

A finer count of the non-interior depths gives the sharper bound
\((96r+114)(n+1)\): \(114(n+1)\) for \(p>2n+2\), \(210(n+1)\) for
\(p\ge n+1\) and \(306(n+1)\) when \(2n+2<3^{85}\)
(Appendix~\ref{sharper}). This refinement is not formalized.

\section{The \texorpdfstring{\(2\)}{2}-adic case}\label{q2sec}
At \(p=2\) every element of \(\mathbb Q_2^*\) has leading digit one.

\begin{corollary}\label{q2}
Let \(n\ge1\) and let \(F\) be a system as in Theorem~\ref{thm} over
\(\mathbb Q_2\). Let \(\rho\) be the rank over \(\mathbb F_2\) of the
\((n+1)\)-by-\(n\) matrix of differences between one exponent vector and
the others. Then \(F\) has at most
\(2^{n-\rho}\cdot256(n+1)(1+r_2(\Lambda))\) nonsingular roots in
\((\mathbb Q_2^*)^n\), with \(\Lambda=\lfloor\log_2(2n+2)\rfloor\).
\end{corollary}
Its written proof is in Appendix~\ref{q2proof}; Lean assumes \(p\) odd.

Some exponential factor is unavoidable over \(\mathbb Q_2\).
\(Y_{\mathbb Q_2}(1,1)=2\) \cite[Theorem 1.2(2)]{PR}, and Lenstra proved
that a trinomial has at most six roots in \(\mathbb Q_2^*\), counted with
multiplicity, and that six occur \cite[Proposition 9.2]{Lenstra}, so
\(Y_{\mathbb Q_2}(1,2)=6\) \cite[Theorem 1.2(3) and Remark 1.3]{PR}.
Phillipson and Rojas prove
\(Y_L(n,2)\ge Y_L(1,1)^{n-1}Y_L(1,2)\) \cite[Theorem 1.5]{PR}, so
\(Y_{\mathbb Q_2}(n,2)\ge3\cdot2^n\). Hence no bound polynomial in \(n\) holds over \(\mathbb Q_2\), and for
\(n\ge12\) the bound of Corollary~\ref{q2} fails without the factor
\(2^{n-\rho}\) (Appendix~\ref{q2proof}).

\section{Formal verification}\label{formal}
The Lean~4 library \texttt{PadicCircuits} builds with Lean v4.34.0 and
a pinned mathlib commit; it is archived with the paper at
\href{https://doi.org/10.5281/zenodo.24721534}{doi:10.5281/zenodo.24721534}. A system lists
\(n+2\) distinct integer exponent vectors, each used in at least one
equation. A solution is eligible if its coordinates are positive, it
satisfies every Laurent equation, and its Jacobian determinant is nonzero.
Lean's \(\texttt{Window.chainCount}\;p\;L\;1\) is \(r_p(L)\), and
Theorem~\ref{thm} reads
\begin{alltt}\footnotesize
theorem CircuitChallenge.bound_window (hp : Odd p) (hn : 1 \(\le\) n)
    (F : CircuitSystem p n) :
    \{x | F.eligible x\}.Finite \(\wedge\)
    \{x | F.eligible x\}.ncard \(\le\)
      256 * (n + 1) * (1 + Window.chainCount p (Nat.log p (2 * n + 2)) 1)
\end{alltt}
Corollaries give \(512(n+1)\), \(768(n+1)\), \(r_p(\Lambda)\le\Lambda\),
and \(256(n+1)(1+k)\) when \(\Lambda\) is below a tower of \(k\) copies of
\(p\). The theorem \texttt{CircuitChallenge.supremum} proves the
\(p\)-adic upper bound of Corollary~\ref{cor}. The lower bound and the real
and complex cases of Corollary~\ref{cor} use the cited theorems. The
inequality \(r_p(\Lambda)\le1+\log^*_2\Lambda\), the sharper constant of
Appendix~\ref{sharper} and Corollary~\ref{q2} are not formalized.

The Lean proof departs from Lemma~\ref{depth}. In place
of the logarithm series it expands prime powers of the factors \(1+x\)
binomially and bounds the same power sums. It fixes a point, takes disks
about it, and prescribes which centers and zeros of \(D\) lie in them; at most
\(2r+5\) distinct depths with that pattern contain an eligible parameter
(\texttt{master\_depths\_at\_trace\_window}). It then counts the patterns. The library uses only Lean's standard
axioms; its README lists the check commands.

\begin{appendices}
\section{The sharper constant}\label{sharper}
This count refines the proof of Lemma~\ref{depth}; Lemma~\ref{disk} is
unchanged. Branch depths \(v(a_i-a_j)\) are integers, so non-interior
integral depths occur only beside the projection of a zero of \(D\) at a
non-integral depth, at most two per projection. A projection at an
integral depth is one marked location instead. Each of the at most
\(m-1\) zeros therefore costs at most \(2\), and each of the at most
\(m-1\) branch points costs \(1\). The same function \(h\) and constant
\(C\) apply on a whole edge, so \(h(t)=v(\log C)\), or the single depth
when \(s\ne0\), occurs at most twice per edge, and there are at most \(2m-1\) edges.
With at most \(2r\) interior tie depths on each of at most \(3m-2\)
segments,
\[
 N\le2r(3m-2)+3(m-1)+2(2m-1)<(6r+7)m,
\]
and \(16N+2(m-1)<(96r+114)m\). For \(p>2n+2\), \(\Lambda=0\) and this
is \(114(n+1)\).

\section{Proof of Lemma~\ref{disk}}\label{diskproof}
For a polynomial \(H\ne0\) put \(d_\varrho(H)=\max\{i:|H_i|\varrho^i
=\max_\ell |H_\ell|\varrho^\ell\}\), where \(H_i\) is its coefficient of
degree \(i\). This index adds under multiplication. Indeed the product
of the last maximizing coefficients strictly dominates every other
summand at their summed index. A linear factor \(z-\alpha\) contributes
one exactly when \(|\alpha|\le\varrho\). Factoring over an algebraic closure
therefore shows that \(d_\varrho\) counts the roots in the closed disk of
radius \(\varrho\), with multiplicity. For this valuation polygon and
for the \(p\)-adic Rolle theorem, the classical background of
Lemma~\ref{disk}, see \cite[Chapter~6, \S\S1.6 and 2.4]{Robert}.

\begin{proof}[Proof of Lemma~\ref{disk}]
For a disk \(u_0+p^{t+1}\Zp\), scale \(u=u_0+p^{t+1}z\) and put
\(\eta=\sqrt p\). All centers have scaled distance at least \(p\).
Write the scaled rational function as \(P/Q\), set \(\Delta=P-Q\), and put
\(\Omega=P'Q-PQ'\). Both \(P,Q\) have no zeros on the radius-\(\eta\)
disk, so the zeros of \(\Omega\) there are those of \(D\) in the corresponding
enlargement. Multiplying \(\Delta\) by powers of the zero-free \(Q\) keeps
its zeros, and \(|M|=p^{-a}\) is small for \(M=p^a\). Choose such an
\(M\ge2\) large enough that the
radius-\(\eta\) Gauss norm of \(M\Delta Q'\) is strictly smaller than that of
\(\Omega\). Every eligible parameter in the disk gives a zero of \(\Delta\) in
\(\Zp\) in the scaled coordinate \(z\). Thus it also gives a zero of
\(H=\Delta Q^{M-1}\), whose derivative satisfies
\[
                H'=Q^{M-2}(\Omega+M\Delta Q'),\qquad d_\eta(H')=J .
\]
The equality uses the strict norm inequality and \(d_\eta(Q)=0\).

Put \(K=d_1(H)\) and \(j=J+1\). If \(K\le j\) then
\(K\le J+1\le16+2J\). Otherwise \(K-1>J\), the last maximizing
index for \(H'\) at radius \(\eta\), while \(|H_j|\le |H_K|\).
Consequently
\[
 |KH_K|\eta^{K-1}<|jH_j|\eta^{j-1}\le |jH_K|\eta^{j-1}.
\]
Since \(\eta=p^{1/2}\), division by \(|KH_K|\eta^{j-1}\) gives
\[
       (K-j)/2<v_p(K)-v_p(j)\le\log_2 K .
\]
For \(K\ge16\), \(2\log_2 K\le K/2\), so \(K\le2j\). For all \(K\)
this yields \(K\le16+2J\).
\end{proof}

\section{Proof of Corollary~\ref{q2}}\label{q2proof}
The line of Section~\ref{gale}, its eligible parameters, Lemma~\ref{depth}
and Lemma~\ref{disk} carry over to \(p=2\) with the same proofs. The
logarithm converges on \(1+2\mathbb Z_2\), so \(G=0\) is still necessary.
Power sums of \(\lambda_\nu\in2\mathbb Z_2\) satisfy
\(v(T_k)\ge\mu+k-q\), and \(k-q>\log_2k\ge v_2(k)\) for \(k>2q\).
Lemma~\ref{disk} uses no logarithm, and its constant comes from
\(v_p(K)\le\log_2K\), which holds for every prime. Hence the eligible
parameters number at most \(256(n+1)(1+r_2(\Lambda))\).

What fails at \(p=2\) is the injectivity from roots to parameters in
Section~\ref{gale}, which used torsion-freeness: \(x^4+x^2-2\) has the
simple roots \(\pm1\) with the same monomial coordinates. Write \(E\) for
the matrix of exponent differences \(\alpha_j-\alpha_0\). Two roots with
the same parameter have quotient \(\varepsilon\) with
\(\varepsilon^{\alpha_j-\alpha_0}=1\) for all \(j\), whose coordinates are
roots of unity in \(\mathbb Q_2\). So \(\varepsilon_i=(-1)^{b_i}\) with
\(b\in\mathbb F_2^n\), and the condition is \(Eb=0\) over
\(\mathbb F_2\). Conversely each such \(\varepsilon\) satisfies
\(F(\varepsilon x)=\varepsilon^{\alpha_0}F(x)\) identically, so it maps
nonsingular roots to nonsingular roots with the same parameter. By
rank and nullity each nonempty fiber has exactly \(2^{n-\rho}\) elements.

For the cutoff in Section~\ref{q2sec}, put \(B_n=256(n+1)(1+r_n)\) with
\(r_n=r_2(\lfloor\log_2(2n+2)\rfloor)\). Then
\(B_{12}=9{,}984<12{,}288=3\cdot2^{12}\), while \(B_{11}=9{,}216>3\cdot2^{11}\).
For \(n\ge12\), \(r_n\ge2\) and \(r_{n+1}\le r_n+1\), so
\(B_{n+1}/B_n\le\frac{14}{13}\cdot\frac43<2\), while \(3\cdot2^n\) doubles.

For comparison, Bihan's Theorem~B bounds the real solutions of a generic
real system on a circuit \(\mathcal C\) with a factor
\(2^{n-\operatorname{rk}(\bar{\mathcal C})}\), where
\(\operatorname{rk}(\bar{\mathcal C})\) is a rank modulo \(2\)
\cite{Bihan}, of the same kind as \(2^{n-\rho}\). For odd \(p\), rescaling
each coordinate by a unit moves the roots with any fixed leading digits
to positive roots of a system with the same support
\cite[Proposition 5.1(2)]{PR}. Hence Theorem~\ref{thm} also bounds all
nonsingular torus roots over \(\Qp\) by
\((p-1)^n\cdot256(n+1)(1+r_p(\Lambda))\). This is the upper half of
\cite[Proposition 5.1(3)]{PR}, which states that the supremum equals
\((p-1)^nY_{\Qp}(n,k)\); only the upper half is used here.

\section{Corrections to version~2}\label{corrections}
This version corrects errors
in version~2 \cite{v2}. No theorem statement, proof or formal check
changes. (1) Section~1 said that Goldstein, Rojas, Stone and Vera recall
a bound of \(n+1\) for circuit systems whose tropical hypersurfaces meet
transversally. With transversality as defined in \cite[\S1.1]{GRSV}, no
such bound holds. Over \(\mathbb Q_3\) the tropical curves of
\(x^{10}-10xy+738\) and \(y-1\) meet transversally, at \((0,0)\) and
\((2,0)\). The system has four positive nonsingular roots, more than
\(n+1=3\): the points \((\xi,1)\) for
the four positive roots \(\xi\) of \(x^{10}-10x+738\)
\cite[Examples 1.4 and 1.6]{KRRZ}, \cite[Examples 2.10 and 6.3]{RZ},
\cite[Example 1.7]{GRSV}. The sentence is removed. (2) Items~2 and~3 of
the proof overview applied the logarithm on every edge, omitting the case
\(s\ne0\), and used the valuation of \(D\) instead of that of \(wD\),
omitting that the window inequality holds only at interior integral
depths. They now follow Section~4, whose proof was correct. (3)
Section~1 quoted the bound \(2n+1\) of Bertrand, Bihan and Sottile
without its genericity hypothesis, which is restored. (4) Section~6
credited the value \(Y_{\mathbb Q_2}(1,2)=6\) to Phillipson and Rojas. It
is Lenstra's; Phillipson and Rojas's Theorem~1.5 deduces the lower bound
\(3\cdot2^n\) from it. (5) Section~1 presented the bound \((Cn)^n\) as
established. Its proof counts the roots with a given valuation vector by
a mixed volume of initial forms \cite[\S3]{Rojas}, which can vanish there:
for odd \(p\), \((x+y-1,\;x+2xy-(1-p)(1+2p))\) has the nonsingular root
\((1-p,p)\), with Jacobian determinant \(1-4p\), while at its valuation
\((0,1)\) both initial forms are \(x-1\). This affects that step, not
necessarily the stated inequality. (6) The comparisons with
\cite[Theorem 1.5]{GRSV} and \cite[Theorem 2.3.10]{Goldstein} were stated
for \(p\ge n+1\) and \(p>n\), which include \(p=2\) at \(n=1\), where
\(3x^{10}+x^2-4\) has six simple roots in \(\mathbb Q_2^*\)
\cite[Remark 1.3]{PR}; they are now made at odd \(p\). Hypothesis
(a) of \cite{GRSV} was described as covering the factor \(u\) as well,
and (b) without saying on which side the zero of \(u\) counts.
(7) The trinomial witness cited for \(p\ge5\) has a double root, and the
earlier work on \(x^{10}-10x+738\) and Zhu's bound at \(p=3\) were not
credited. Zhu's bound covers every trinomial over \(\mathbb Q_3\) with
\(m\) simple positive torus roots. Multiplying by a monomial keeps them
and gives a polynomial with nonzero constant term. By Hensel's lemma, a
close enough rational approximation of its coefficients has a simple
root in each of \(m\) disjoint small disks about them, with the same
leading digit. Clearing denominators gives an integer trinomial with at
least \(m\) such roots, so \(m\le4\). (8) The Gale reduction was not credited to Bihan and Sottile and
to Goldstein, Rojas, Stone and Vera, nor the sharpness of Bihan's bound to
Bihan. (9) The proof of Corollary~\ref{q2} said that all of Section~\ref{gale} carries over to
\(p=2\); injectivity does not. This version also cites Rojas and Zhu, uses
only the upper half of \cite[Proposition 5.1(3)]{PR} in Appendix~\ref{q2proof}, and
says how the Lean proof departs from Lemma~\ref{depth}.
\end{appendices}

\end{document}